\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={At least one of beta(4), beta(6), ..., beta(32) is irrational},
 pdfauthor={twinheterodox},pdfsubject={An isolated-pole denominator refinement for even Dirichlet beta values}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}

\numberwithin{equation}{section}
\title{At least one of $\beta(4),\beta(6),\ldots,\beta(32)$ is irrational}
\author{twinheterodox\\[2pt]\normalsize Prepared with Codex}
\date{11 November 2026}
\begin{document}
\maketitle
\begin{abstract}
For the Dirichlet beta function, we prove that at least one of
$\beta(4),\beta(6),\ldots,\beta(32)$ is irrational. This reduces
Krisman's seventeen-value set $\beta(4),\beta(6),\ldots,\beta(36)$
\cite{krisman} to fifteen values. The improvement comes from a sharper
denominator estimate for his construction.
\end{abstract}
\section{The result and the denominator improvement}\label{sec:introduction}
For $s>1$, let
\[
 \beta(s)=\sum_{t=0}^{\infty}\frac{(-1)^t}{(2t+1)^s}
\]
be the Dirichlet beta function. Its values at positive odd integers are
nonzero rational multiples of powers of $\pi$. The arithmetic of its
even values is much less understood. We prove the following finite-set
result.

\begin{theorem}\label{thm:main}
At least one of $\beta(4),\beta(6),\ldots,\beta(32)$ is irrational.
\end{theorem}

Krisman \cite[Theorem 1.1]{krisman} proves the corresponding assertion
through $\beta(36)$, with seventeen candidate values. We reduce the
number of candidates to fifteen by improving the denominator estimate
in his construction and then choosing new parameters.

We construct a sequence of linear forms in
$1,\beta(4),\beta(6),\ldots,\beta(32)$ with rational coefficients.
If all fifteen beta values were rational, one fixed integer would
clear their denominators. Multiplying the forms by that integer and
by factors clearing their coefficients would produce a sequence of
integers. We show that this sequence tends to zero but has infinitely
many nonzero terms, which is impossible.

\subsection{Where the saving occurs}
Krisman's rational functions have integer zeros and half-integer poles.
Their second derivatives produce sequences of linear forms in even
beta values beginning at $\beta(4)$. The denominator-clearing factors
must be small enough for the cleared forms still to tend to zero.

We call the integer $a$ the address of the pole $-a-\tfrac12$.
At an odd prime $p$, a local denominator comes from differences between
addresses that agree modulo $p$. If an address is alone in its residue
class, none of its principal-part coefficients has a denominator divisible
by $p$.
The rational constant of the linear form also contains evaluation
denominators. At a fixed evaluation point, however, only one residue
class can have a denominator divisible by $p$. A zero identity expresses
the same contribution using poles on either side of that point. When
the troublesome class contains just one pole, we choose the side that
avoids it.

Thus only classes containing at least two pole addresses enter the
large-prime cost. Krisman's argument already removes primes larger
than the pole span \cite[Section 4.3]{krisman}; retaining this information
also for smaller primes provides the saving used here. A related
exceptional-group cancellation appears in
\cite[Section 3.2]{finite}. The refinement here is the use of isolated
pole classes in the explicit denominator estimate.

\subsection{Construction, nonvanishing, and sources}
The rational kernel and its local valuation framework follow
\cite[Sections 2--6]{krisman}. The second-derivative device adapts
Rivoal's construction for odd zeta values \cite[Section 2]{rivoal}.
The role of zeros throughout the pole region in controlling rational
constants is also present in Zudilin's work
\cite[proof of Lemma 1]{zudilin}.

Smallness of the forms does not ensure that they are nonzero.
We use the prime-dilation argument of \cite[Section 4]{powered},
which implements the auxiliary-prime principle of Lai and Sprang
\cite[Lemma 2.3]{laisprang}. At indices equal to a fixed base index
times a large prime, a rescaling makes every beta coefficient vanish
modulo that prime while the rational constant reduces to a fixed,
nonzero seed constant. Section~\ref{sec:nonvanishing} gives the
calculation for the present parameters.

We use $v_p$ for the valuation on $\Q$ normalized by $v_p(p)=1$,
with $v_p(0)=+\infty$. A rational number is \emph{integral at $p$}
if its denominator is prime to $p$, and is a \emph{unit at $p$} if
its numerator is also prime to $p$. Congruences are taken in the ring
$\Z_{(p)}$ of rationals integral at $p$. The proof otherwise uses
partial fractions, Stirling's formula, and the prime number theorem.

\section{A sequence of linear forms}\label{sec:forms}
\subsection{Zeros, poles, and the choice of parameters}
The integer zeros have two tasks: they remove initial terms from the
infinite sum and give identities for the rational correction terms.
The half-integer poles produce beta values. Varying their orders
across the pole interval improves the balance between denominator
growth and analytic decay.

Two differentiations raise each partial-fraction exponent by two.
Reflection will remove the odd beta indices, so a largest pole order
of $31$ leaves $32$ as the largest even index. The other parameters
below are chosen so that the decay exceeds the denominator cost,
as verified in Section~\ref{sec:decay}.

Fix
\begin{equation}\label{eq:parameters}
 S=31,\qquad r=\frac34,\qquad N=96,\qquad
 \delta_j=\frac{j}{96}\quad(0\le j\le30),
\end{equation}
and let $n$ range over positive multiples of $N$. Define the blocks
and their combined pole orders by
\[
 I_j(n)=[\delta_jn,(1-\delta_j)n]\cap\Z,\qquad
 B_a(n)=\#\{j:a\in I_j(n)\}\quad(0\le a\le n).
\]
The block $I_0(n)$ contains every address. At $n=96$, the successive
blocks are $[0,96],[1,95],\ldots,[30,66]$, so the orders rise from
one at the ends to $31$ in the middle. The base $N=96$ makes these
endpoints and $rn$ integral. We often suppress $n$ in $B_a(n)$.

Put
\[
 \Lambda_n=[-(1+r)n-1,rn]\cap\Z,
 \qquad
 R_n(t)=\frac{(2t+n+1)\prod_{\ell\in\Lambda_n}(t-\ell)^3}
 {\prod_{a=0}^{n}(t+a+\tfrac12)^{B_a}}.
\]
Two degree parameters will track the factorial normalization:
\begin{equation}\label{eq:degree-parameters}
 \gamma=\sum_{j=0}^{30}(1-2\delta_j)=\frac{341}{16},
 \qquad G=\gamma-3(1+2r)=\frac{221}{16}.
\end{equation}
There are $\gamma n+31$ denominator factors and
$3\#\Lambda_n=\tfrac{15}{2}n+6$ integer zero factors, counted with
multiplicity. Including the linear prefactor gives
$\deg R_n=-Gn-24$, so $R_n$ is proper and decays rapidly at infinity.
The prefactor cancels one order at the central pole; nominal pole
orders remain convenient, with the corresponding leading coefficient
equal to zero.

Reflection about $-(n+1)/2$ permutes the zeros and the pole blocks.
Since $\gamma n$ and $3\#\Lambda_n$ are even, the prefactor and
denominator both change sign. Hence
\begin{equation}\label{eq:reflection}
 R_n(-n-1-t)=R_n(t).
\end{equation}

\subsection{The beta expansion}
Write the partial fractions as
\[
 R_n(t)=\sum_{a=0}^{n}\sum_{i=1}^{B_a}
                   \frac{a_{i,a}}{(t+a+\tfrac12)^i},
\]
and set absent coefficients to zero. Let
\[
 (i)_2=i(i+1),\qquad
 \sigma_a(s)=\sum_{h=0}^{a-1}\frac{(-1)^h}{(2h+1)^s}.
\]
Differentiating twice and shifting each beta series gives
\begin{align}
 L_n&=\sum_{t=0}^{\infty}(-1)^tR_n''(t)
       =\rho_n+\sum_{i=1}^{31}\tau_{i,n}\beta(i+2),
                                                \label{eq:forms}\\
 \tau_{i,n}&=2^{i+2}(i)_2\sum_{a=0}^{n}(-1)^a a_{i,a},
                                                \label{eq:beta-coeff}\\
 \rho_n&=-\sum_{a=0}^{n}\sum_{i=1}^{B_a}
              (-1)^a2^{i+2}(i)_2a_{i,a}\sigma_a(i+2).
                                                \label{eq:constant}
\end{align}
All exponents in the shifted series are at least three, so the
rearrangements are absolutely convergent. Uniqueness of partial
fractions in \eqref{eq:reflection} gives
$a_{i,n-a}=(-1)^ia_{i,a}$. Since $n$ is even, every $\tau_{i,n}$
with odd $i$ vanishes. Thus
\begin{equation}\label{eq:target-span}
 L_n\in\Q+\Q\beta(4)+\Q\beta(6)+\cdots+\Q\beta(32).
\end{equation}

The triple zeros give two identities we shall use separately:
\begin{equation}\label{eq:zeros}
 R_n''(t)=0\quad(0\le t\le rn),\qquad
 R_n''(-\ell)=0\quad(1\le\ell\le n),
\end{equation}
where the arguments are integers. The first starts the analytic sum
beyond $rn$. The second controls the denominators of $\rho_n$.

\section{Only repeated pole classes contribute}\label{sec:denominators}
\subsection{Two expressions for each rational correction}
The finite harmonic sums in \eqref{eq:constant} introduce denominators
larger than the distances between poles. Bounding their terms separately
would lose useful cancellation. We first group them at the integer
zeros from \eqref{eq:zeros}.

For $1\le\ell\le n$, put
\[
 T(\ell,a)=\sum_i(i)_2a_{i,a}
                         (a-\ell+\tfrac12)^{-i-2}.
\]
Changing variables from $h$ to $\ell=a-h$ in \eqref{eq:constant}
gives
\begin{equation}\label{eq:groups}
 \rho_n=-\sum_{\ell=1}^{n}(-1)^\ell
                               \sum_{a\ge\ell}T(\ell,a).
\end{equation}
On the other hand, $R_n''(-\ell)=0$ says
\begin{equation}\label{eq:complement}
 \sum_{a\ge\ell}T(\ell,a)=-\sum_{a<\ell}T(\ell,a).
\end{equation}
Thus each group in \eqref{eq:groups} can be represented using poles
on either side of $-\ell$.

Fix an odd prime $p$. An evaluation denominator is divisible by $p$
exactly when $2(a-\ell)+1\equiv0\pmod p$. The troublesome addresses
therefore form one residue class. If this class contains only one
address, one side of \eqref{eq:complement} avoids it entirely.

\begin{example}\label{ex:isolated}
Consider addresses $0,\ldots,12$ modulo $11$. The only repeated
classes are $\{0,11\}$ and $\{1,12\}$; addresses $2,\ldots,10$
are isolated. For $\ell=3$, the evaluation denominator is divisible
by $11$ only at $a=8$. Choosing the side $a<3$ in
\eqref{eq:complement} removes that denominator. To make this useful,
we must also control the coefficients of the terms that remain.
\end{example}

\subsection{Local coefficients at isolated and repeated poles}
Let $p$ be odd and $p^2>7n$. For an address $a$, define
\begin{align*}
 N_{p,j}(a)&=\#\{b\in I_j(n):b\equiv a\pmod p\},\\
 c_p(a)&=3\#\{\ell\in\Lambda_n:p\mid2a+1+2\ell\}
                              +\ind_{p\mid n-2a},\\
 F_p(a)&=\sum_{j=0}^{30}N_{p,j}(a)-c_p(a).
\end{align*}
The value of $F_p(a)$ depends only on the residue class of $a$.

\begin{lemma}\label{lem:local}
For $1\le i\le B_a$,
\begin{equation}\label{eq:local-bound}
 v_p(a_{i,a})\ge i-F_p(a).
\end{equation}
If $a$ is the only address in its class modulo $p$, every $a_{i,a}$
is integral at $p$. This latter assertion holds for every odd $p$.
\end{lemma}
\begin{proof}
At $t=-a-\tfrac12+u$, remove the nominal pole. The remaining series is
\begin{equation}\label{eq:local-series}
 (n-2a+2u)\prod_{\ell\in\Lambda_n}(-a-\tfrac12-\ell+u)^3
                  \prod_{b\ne a}(b-a+u)^{-B_b}.
\end{equation}
Its coefficient of $u^{B_a-i}$ is $a_{i,a}$.

Say a series has bound $(e,\lambda)$ at $p$ if its degree-$d$
coefficient has valuation at least $e-d\lambda$. Products add the
first parameters. A linear numerator factor divisible by $p$ has
bound $(1,1)$; a reciprocal factor whose constant term has valuation
one has bound $(-1,1)$. Unit denominator factors have integral
series. These are the local-series estimates of
\cite[Section 4.1]{krisman}, directly from the geometric series.

All nonzero integer differences involved have absolute value below
$7n<p^2$. The numerator in \eqref{eq:local-series} contributes
$c_p(a)$, and the other poles contribute
$-\sum_jN_{p,j}(a)+B_a$. Extraction of degree $B_a-i$ then gives
\eqref{eq:local-bound}. At the central pole the prefactor has zero
constant term; the bound $(1,1)$ remains valid since its linear
coefficient is a $p$-unit.

If $a$ is isolated, every difference $b-a$ with $b\ne a$ is a
$p$-unit. All factors in \eqref{eq:local-series} then have integral
series at $p$, since $p$ is odd. No Taylor-degree loss is needed.
\end{proof}

\begin{proposition}[The isolated-pole refinement]\label{prop:isolated}
For an odd prime $p\le n$ with $p^2>7n$, let $M_p$ be the maximum
of $F_p(a)$ over addresses in residue classes containing at least
two addresses. Set
\begin{equation}\label{eq:large-exponent}
 e_p=\max(0,M_p+2).
\end{equation}
Then $p^{e_p}\rho_n$ and every $p^{e_p}\tau_{i,n}$ are integral
at $p$. For every prime $p>n$, these coefficients are integral at
$p$ without a multiplier.
\end{proposition}
\begin{proof}
At a repeated class, Lemma~\ref{lem:local} bounds a coefficient
below by $1-M_p$; at an isolated class it is integral. This already
controls the beta coefficients.

In a group \eqref{eq:complement}, terms with unit evaluation
denominators have valuation at least $\min(0,1-M_p)\ge-e_p$.
If the troublesome class is isolated, choose the side that avoids
its address. If it is repeated, its evaluation denominators have
valuation one, so each corresponding term has valuation at least
\[
 i-F_p(a)-(i+2)\ge-M_p-2\ge-e_p.
\]
In either case the group has valuation at least $-e_p$. Summing
\eqref{eq:groups} proves the assertion for $\rho_n$.

If $p>n$, all pole classes are isolated. Their coefficients are
integral, and at least one side of \eqref{eq:complement} has only
unit evaluation denominators. This proves the last assertion even
when a denominator on the other side has higher valuation.
\end{proof}

The complement identity is already used for $p>n$ in
\cite[Lemma 4.6]{krisman}. The extra information in
Lemma~\ref{lem:local} allows the same reasoning to discard isolated
classes when $p\le n$. In the important range $n/2<p<n$, only
classes with least representative at most $n-p$ are repeated.

\subsection{A common clearing factor}
Appendix~\ref{app:small} defines clearing exponents at the remaining
primes, namely $2$ and the odd primes with $p^2\le7n$. Together with
\eqref{eq:large-exponent}, and $e_p=0$ for $p>n$, they give a
positive integer
\begin{equation}\label{eq:Dn}
 D_n=\prod_{p\le n}p^{e_p},\qquad
 D_n\rho_n,\ D_n\tau_{i,n}\in\Z.
\end{equation}
The estimates proved there are
\begin{align}
 e_p-Gv_p(n!)&\le128(\lambda_p+1),
 &\lambda_p&=\lfloor\log_p(7n)\rfloor
 &&(p\text{ odd},\ p^2\le7n),                 \label{eq:small-cost}\\
 e_2-Gv_2(n!)&\le15n+36+107(\lambda_2+1),
 &\lambda_2&=\lfloor\log_2n\rfloor.           \label{eq:two-cost}
\end{align}
The small odd primes therefore cost $O(\sqrt n\log n)=o(n)$ in
$\log D_n-G\log(n!)$, while $2$ contributes at most
$15n\log2+o(n)$. The next section estimates the large primes and
compares the total cost with the decay of $L_n$.

\section{Decay after clearing denominators}\label{sec:decay}
To prove that $D_nL_n\to0$, we compare denominator growth with decay
of the forms. The factorial growth of $D_n$ is matched by the factorial
decay of $L_n$. After these contributions cancel, we will bound the
remaining denominator growth rate by $8.2+15\log2$ and the decay rate
from below by $18.83$. Since
\[
 8.2+15\log2-18.83<-0.23,
\]
the cleared forms will tend to zero exponentially. The two denominator
terms come from the large odd primes and from $2$, respectively.
The small odd primes contribute only $o(n)$ after factorial normalization.

\subsection{The arithmetic envelope}
For a large prime write $x=n/p$. If $1<x<2$, a repeated address
class has its least representative between $0$ and $n-p$. Dividing
by $p$ restricts the corresponding variable $y$ to $[0,x-1]$.
For $x\ge2$, every residue class is repeated and we use a full period.

For real $x\ge1$, define
\begin{align*}
 N_j(x,y)&=\#\{h\in\Z:\delta_jx\le y+h\le(1-\delta_j)x\},\\
 C(x,y)&=\lfloor y+rx+\tfrac12\rfloor
                         -\lfloor y-(1+r)x+\tfrac12\rfloor,\\
 f(x,y)&=2+\sum_{j=0}^{30}N_j(x,y)-3C(x,y),\\
 J_x&=\begin{cases}[0,x-1],&1\le x<2,\\ {}[0,1],&x\ge2,\end{cases}
 \qquad
 e(x)=\max\left(0,\max_{y\in J_x}f(x,y)\right)-G\lfloor x\rfloor.
\end{align*}
The subtraction $G\lfloor x\rfloor$ removes the factorial contribution:
for $x=n/p$ and $p^2>7n$, Legendre's formula gives
$Gv_p(n!)=G\lfloor n/p\rfloor$.
At $x=n/p$ and $y=a/p$, $N_j(x,y)=N_{p,j}(a)$. Since $p$ is odd
and the interval endpoints are integers, $C(x,y)$ counts the
$\ell\in[-(1+r)n,rn-1]\cap\Z$ for which $p\mid2a+1+2\ell$.
Thus $3C(x,y)$ omits the two endpoint contributions and the prefactor indicator
from $c_p(a)$. Hence
Proposition~\ref{prop:isolated} gives
\begin{equation}\label{eq:prime-envelope}
 e_p-G\lfloor n/p\rfloor\le e(n/p).
\end{equation}
The restriction to $J_x$ for $x<2$ is where isolated pole classes
lower the estimate.

The interval defining $N_j$ is closed, so its exact expression is
\[
 N_j(x,y)=\lfloor y-\delta_jx\rfloor
               -\lceil y-(1-\delta_j)x\rceil+1.
\]
It is at most $(1-2\delta_j)x+1$, while $C(x,y)\ge(1+2r)x-1$.
Consequently
\begin{equation}\label{eq:envelope-tail}
 e(x)\le36+G\{x\},\qquad \{x\}=x-\lfloor x\rfloor.
\end{equation}
This bound also holds after replacing $e(x)$ by $\max(e(x),0)$.

\subsection{A finite partition and the prime sum}
To turn the prime costs into an exponential bound for $D_n$, we use
the prime number theorem. For fixed $1\le a<b$, it gives
\[
 \sum_{a<n/p<b}\log p=n(1/a-1/b)+o(n).
\]
The factor $1/a-1/b=\int_a^b dx/x^2$ explains why the total prime
cost is controlled by $\int_1^\infty e(x)\,dx/x^2$.
We compute the integral on $[1,400]$ by a finite partition and bound
the remaining tail.

The dependence on $y$ changes only at the affine offsets
\begin{equation}\label{eq:offsets}
 \delta_jx,\quad(1-\delta_j)x\quad(0\le j\le30),
 \qquad -rx-\tfrac12,\quad(1+r)x-\tfrac12,
\end{equation}
taken modulo one. On $[1,400]$, include every integer and every
point at which two distinct offsets coincide modulo one. For offsets
$sx+t$ and $s'x+t'$ with $s\ne s'$, these points are
$(t'-t+h)/(s-s')$, $h\in\Z$, whenever they lie in that interval.
There are $38\,372$ distinct event points.

Between consecutive events, the offsets keep their order, and
$\lfloor x\rfloor$ is unchanged. The moving boundary $x-1$ for
$x<2$ is itself the offset $x$ modulo one. Thus $e$ is constant on
each open event interval. At a non-event $x$, a breakpoint value
in $y$ equals one of its neighbouring cell values. At $y=0$ the
outer pole block takes its right-hand value; at $y=x-1$ it takes
its left-hand value. Checking the open cells inside $J_x$ therefore
also captures its boundary maxima.

For each event interval $(a,b)$, its contribution to
$\int_1^{400}e(x)\,dx/x^2$ is
$e((a+b)/2)(1/a-1/b)$. Exact rational computation, rounding each
contribution upwards to a multiple of $2^{-64}$, gives
\begin{equation}\label{eq:body-certificate}
 A_{\rm body}\le
 \frac{73794151590486879261}{9223372036854775808}.
\end{equation}
The rounding is upwards also for negative contributions.
For an integer $X\ge2$, \eqref{eq:envelope-tail} gives
\begin{align*}
 \int_X^\infty\frac{\max(e(x),0)}{x^2}\,dx
 &\le\frac{36}{X}+\frac G2\sum_{h=X}^\infty\frac1{h^2}\\
 &\le\frac{36}{X}+\frac{G}{2(X-1)}.
\end{align*}
At $X=400$ this is $34253/319200$. Together with
\eqref{eq:body-certificate}, the certified upper bound is
\begin{equation}\label{eq:A-certificate}
 A_{\rm cert}
 =\frac{745969417189431202995707}{92003136067626388684800}
 =8.10808684435616\ldots<\frac{41}{5}.
\end{equation}
The exact partition and two calculations of its cell maxima are
supplied with the paper; Section~\ref{sec:computations} describes them.

\begin{proposition}\label{prop:D-size}
As $n\to\infty$ through positive multiples of $96$,
\begin{equation}\label{eq:D-size}
 \log D_n\le G\log(n!)+n\left(\frac{41}{5}+15\log2+o(1)\right).
\end{equation}
\end{proposition}
\begin{proof}
The prime-number-theorem estimate above, summed over the finite
partition, yields its integral contribution.
Each event point can equal $n/p$ for at most one prime; by
\eqref{eq:envelope-tail}, all such primes together cost $O(\log n)$.

For the tail replace $e$ by $\max(e,0)$ on $[400,\infty)$.
The omitted small primes eventually lie there and may now be inserted
in an upper bound. On a fixed interval $[400,M]$, finite partitions
and the prime number theorem give the integral estimate. The remaining
primes $p\le n/M$ contribute at most
$(36+G)\vartheta(n/M)=O(n/M)$ by Chebyshev's bound, where
$\vartheta(u)=\sum_{p\le u}\log p$. Letting $M$ tend to infinity proves
\[
 \sum_{\substack{p\le n\\p^2>7n}}
     (e_p-G\lfloor n/p\rfloor)\log p
 \le n(A_{\rm cert}+o(1)).
\]
Add \eqref{eq:small-cost} and \eqref{eq:two-cost}. The small odd
primes cost $o(n)$, and $2$ costs at most $15n\log2+o(n)$.
Finally use $A_{\rm cert}<41/5$.
\end{proof}

\subsection{The real phase and its maximum}
Write $H(u)=u\log u$ for $u>0$, with $H(0)=0$, and set
\begin{equation}\label{eq:phase}
 \Phi(x)=3\bigl(H(x+1+r)-H(x-r)\bigr)
 -\sum_{j=0}^{30}\bigl(H(x+1-\delta_j)-H(x+\delta_j)\bigr),
 \quad x\ge r.
\end{equation}
This phase records the exponential size of the numerator and pole
products after their factorial normalization.

\begin{lemma}\label{lem:phase}
For $x\ge r$, $\Phi(x)<-18.83$. For $x\ge3$,
$\Phi'(x)\le-3/x$.
\end{lemma}
\begin{proof}
For $x>r$, the sign of $\Phi'(x)$ is the sign of
\[
 (x+1+r)^3\prod_{j=0}^{30}(x+\delta_j)
                  -(x-r)^3\prod_{j=0}^{30}(x+1-\delta_j).
\]
Put $x=r+z$ and clear positive denominators. The resulting polynomial
can be taken as
\begin{equation}\label{eq:critical-polynomial}
 P(z)=(2z+5)^3\prod_{j=0}^{30}(96z+72+j)
                       -8z^3\prod_{j=0}^{30}(96z+168-j).
\end{equation}
Its degree is $33$. Exact multiplication shows that its coefficients
in degrees $0,1,2$ are positive and all remaining coefficients are
negative. Descartes' rule of signs, together with $P(0)>0$ and its
negative leading coefficient, therefore gives exactly one positive
zero. Thus $\Phi$ increases to a unique global maximum and then
decreases.

Exact evaluations of $P$ bracket the maximum point $x_*$ by
\[
 \frac{378667493}{500000000}<x_*<\frac{757334987}{1000000000}.
\]
Rational logarithm enclosures on this interval give
\begin{equation}\label{eq:phase-certificate}
 \Phi(x_*)\le-\frac{18835112315041}{10^{12}}<-18.83.
\end{equation}
These finite checks are reproducible directly from
\eqref{eq:critical-polynomial}. For the logarithms, reduce the
argument to $1\le y\le2$ and use
\[
 \log y=2\sum_{j=0}^{47}\frac{w^{2j+1}}{2j+1}+R,
 \qquad w=\frac{y-1}{y+1},\qquad
 0\le R\le\frac{2w^{97}}{97(1-w^2)}.
\]
The same enclosure supplies $\log2$ when rescaling the argument.

To control the infinite tail, use $\log(1+u)\le u$ and
\[
 \log\frac{x+1-\delta_j}{x+\delta_j}
 =\int_{x+\delta_j}^{x+1-\delta_j}\frac{dt}{t}
 \ge\frac{1-2\delta_j}{x+1}.
\]
For $x\ge3$ these give
\[
 x\Phi'(x)\le3(1+2r)\frac{3}{3-r}-\frac{3\gamma}{4}
                  =-\frac{383}{64}<-3.
\]
\end{proof}

\subsection{Uniform estimates and the infinite sum}
For real $t\ge rn+1$, every factor of $R_n(t)$ is positive. Its
gamma-product expression is
\[
 R_n(t)=(2t+n+1)
 \left(\frac{\Gamma(t+(1+r)n+2)}{\Gamma(t-rn)}\right)^3
 \prod_{j=0}^{30}
 \frac{\Gamma(t+\delta_jn+\tfrac12)}
      {\Gamma(t+(1-\delta_j)n+\tfrac32)}.
\]
Stirling's formula, uniformly for real arguments at least one, yields
\begin{equation}\label{eq:stirling}
 \log R_n(t)=-G\log(n!)+n\Phi(t/n)+O(\log(n+t)).
\end{equation}
The potentially small argument $t-rn$ is still at least one, even
when $(t-rn)/n\to0$. Its Stirling remainder and the logarithmic
term omitted from $u\log u-u$ are therefore $O(\log(n+t))$.
Every other argument is bounded below by a positive multiple of $n$.
The $n\log n$ and linear terms give $-G\log(n!)$, up to $O(\log n)$.
This explains the uniformity of \eqref{eq:stirling} down to $t=rn+1$.

Differentiation costs only a power of $\log n$. Indeed,
\[
 \frac{R_n'(t)}{R_n(t)}
 =\frac{2}{2t+n+1}+3\sum_{\ell\in\Lambda_n}\frac1{t-\ell}
                       -\sum_{a=0}^{n}\frac{B_a}{t+a+\tfrac12}.
\]
The reciprocals of the consecutive zero distances sum to $O(\log n)$,
and their squares sum to $O(1)$, uniformly for $t\ge rn+1$.
The corresponding pole sums are bounded since $r>0$. Differentiating
this identity gives
\begin{equation}\label{eq:derivative-size}
 |R_n''(t)|\le C(1+\log n)^2R_n(t)
\end{equation}
for a fixed $C$.

Only terms $t\ge rn+1$ remain in $L_n$ by \eqref{eq:zeros}.
For $t\le3n$, equations \eqref{eq:stirling}--\eqref{eq:derivative-size}
and Lemma~\ref{lem:phase} bound the $O(n)$ terms by a polynomial
in $n$ times $(n!)^{-G}e^{-18.83n}$. For $t>3n$, the derivative
bound for $\Phi$ gives
\[
 \Phi(t/n)\le\Phi(3)-3\log(t/(3n)).
\]
The resulting power tail dominates the fixed factor $(1+t/n)^C$
from the error in \eqref{eq:stirling}; its sum adds only a polynomial
factor in $n$. We obtain
\begin{equation}\label{eq:L-size}
 |L_n|\le(n!)^{-G}\exp\bigl(n(-18.83+o(1))\bigr).
\end{equation}
Combining this with Proposition~\ref{prop:D-size},
\begin{equation}\label{eq:cleared-decay}
 \limsup_{\substack{n\to\infty\\96\mid n}}
       \frac1n\log|D_nL_n|
 \le\frac{41}{5}+15\log2-\frac{1883}{100}
 =-0.2327922916\ldots<-0.23.
\end{equation}
Thus the forms tend to zero after their coefficient denominators are
cleared. It remains to ensure that infinitely many are nonzero under
the rationality hypothesis.

\section{A nonzero seed and prime dilation}\label{sec:nonvanishing}
\subsection{The seed that survives dilation}
We follow \cite[Section 4]{powered}: at indices $n=Np$, with fixed
$N=96$ and $p$ an increasing prime, a rescaling will separate the
rational constant from all beta coefficients modulo $p$.
The half-integer poles are easier to count in the centred coordinate
$x=2t+n+1$. Define
\[
 F_n(x)=\frac{x\prod_{\substack{v\text{ odd}\\|v|\le(1+2r)n+1}}(x-v)^3}
                  {\prod_{a=0}^{n}(x-n+2a)^{B_a(n)}}.
\]
Counting factors of two gives
\begin{equation}\label{eq:coordinate-change}
 R_n(t)=2^{Gn+25}F_n(2t+n+1),\qquad
 L_n=2^{Gn+27}\ell_n,
\end{equation}
where $\ell_n$ is the alternating sum of $F_n''(2t+n+1)$.
Write
\[
 F_n(x)=\sum_{a=0}^{n}\sum_{i=1}^{B_a(n)}
                      \frac{c_{n;a,i}}{(x-n+2a)^i}.
\]
The corresponding coefficient of $R_n$ is
$a_{i,a}=2^{Gn+25-i}c_{n;a,i}$. In these coordinates the beta expansion is
\begin{equation}
 \ell_n=\sum_{a,i}(-1)^a(i)_2c_{n;a,i}
                          \bigl(\beta(i+2)-\sigma_a(i+2)\bigr),
                                                       \label{eq:ell}
\end{equation}
with rational constant
\begin{equation}
 q_n=-\sum_{a,i}(-1)^a(i)_2c_{n;a,i}\sigma_a(i+2).       \label{eq:q}
\end{equation}
Odd beta coefficients vanish by the same
reflection as before.

At the base index put
\begin{equation}\label{eq:seed-parameters}
 L=(1+2r)N=240,\quad W=\gamma N=2046,\quad GN=1326.
\end{equation}
Take an odd prime $p>337=N+L+1$. In $F_{Np}(pu)$, a numerator
zero divisible by $p$ is $pv$ with $v$ odd and $|pv|\le Lp+1$.
Since $L$ is even, this leaves $|v|\le L-1=239$. The selected pole
addresses are $pa$, and $B_{pa}(Np)=B_a(N)$. The resulting seed is
\begin{equation}\label{eq:seed}
 \widetilde F(u)=
 \frac{u\prod_{\substack{v\text{ odd}\\|v|\le239}}(u-v)^3}
      {\prod_{a=0}^{96}(u-96+2a)^{B_a(96)}}.
\end{equation}
In particular, its last zero is $239$, rather than the untrimmed
endpoint $241$. The two outer zeros are lost when the divisible
factors are selected.

The selected prefactor, zeros, and poles contribute respectively
$1$, $3L$, and $-(W+31)$ to the exponent of $p$. This determines
\begin{equation}\label{eq:A0}
 A_0=W-3L+30=1356,\qquad \tau=A_0+2=1358.
\end{equation}
The extra two in $\tau$ will match the two differentiations.

\subsection{Selected and nonselected coefficients}
A block $[pa,pb]\cap\Z$ contains $b-a$ representatives of each
nonzero residue modulo $p$, and $b-a+1$ representatives of zero.
Our blocks have $a=j$ and $b=96-j$. Summing over the $31$ blocks
therefore gives weighted counts $W$ for every nonzero residue and
$W+31$ for zero. These different counts account for the valuation
separation between selected and nonselected poles.

Let $\widetilde c_{a,i}$ be the principal-part coefficients of
$\widetilde F$.

\begin{lemma}\label{lem:dilation}
For all sufficiently large odd primes $p$,
\begin{align}
 p^{A_0-i}c_{Np;pa,i}&\equiv-\widetilde c_{a,i}\pmod p,
                                                       \label{eq:selected}\\
 v_p(c_{Np;a,i})&\ge-GN+i\qquad(p\nmid a).              \label{eq:other}
\end{align}
The scaled coefficients in \eqref{eq:selected} are integral at $p$.
\end{lemma}
\begin{proof}
After the selected factors are removed from $F_{Np}(pu)$, all remaining
factors are units whose reductions are independent of $u$. Their
combined unit is $-1$. To see the sign, the $Lp$ odd numbers from
$-Lp+1$ to $Lp-1$ contain each residue class $L$ times. Wilson's
theorem gives nonzero product $(-1)^L=1$. The extra endpoints
$\pm(Lp+1)$ contribute $-1$, also after cubing. In the denominator,
Fermat's theorem removes the factors $2^{p-1}$, and the total
denominator unit is $(-1)^W=1$. Thus
\begin{equation}\label{eq:function-congruence}
 p^{A_0}F_{Np}(pu)\equiv-\widetilde F(u)\pmod p.
\end{equation}

For coefficient extraction, put $u=96-2a+w$ and remove the nominal
pole by multiplying by $w^{B_a(96)}$. The local series after scaling
lies in $\Z_{(p)}[[w]]$: the other selected pole differences
$2(b-a)$ are units, and every unselected denominator has a unit
constant term and an integral geometric-series inverse. Reduction
therefore commutes with extraction of degree $B_a-i$. That coefficient
is $p^{A_0-i}c_{Np;pa,i}$, proving \eqref{eq:selected}.
Terms analytic at this pole begin in degree $B_a$ after pole removal,
so they do not affect the extraction.

At a nonselected pole address $a$, the prefactor is a $p$-unit.
Each numerator residue class contains at least $L$ zeros before
cubing, whereas a nonzero pole-address class has weighted count $W$.
After removing its pole of order $B_a$, the local series has bound
$(3L-W+B_a,1)$ in the terminology of Lemma~\ref{lem:local}.
All nonzero differences have absolute value below $p^2$ since
$p>337$. Extracting degree $B_a-i$ yields
$v_p(c_{Np;a,i})\ge3L-W+i=-GN+i$.
\end{proof}

\subsection{Why the rational constant remains}
Define the seed constant
\begin{equation}\label{eq:seed-constant}
 \widetilde q=-\sum_{a=0}^{96}\sum_i(-1)^a(i)_2
                          \widetilde c_{a,i}\sigma_a(i+2).
\end{equation}

\begin{proposition}\label{prop:surviving}
Every beta coefficient of $p^\tau\ell_{Np}$ is divisible by $p$,
and
\begin{equation}\label{eq:surviving}
 p^\tau q_{Np}\equiv-\chi_4(p)\widetilde q\pmod p,
 \qquad \chi_4(p)=(-1)^{(p-1)/2}.
\end{equation}
All scaled quantities reduced here are integral at $p$.
\end{proposition}
\begin{proof}
Write $s=i+2$. At a selected pole, $\tau-s=A_0-i$, so
\eqref{eq:selected} says that the scaled coefficient
$p^\tau(i)_2c_{Np;pa,i}$ has valuation at least $s>0$.
Thus this contribution to the beta coefficient vanishes modulo $p$,
while leaving enough powers of $p$ to cancel a harmonic denominator
of exponent $s$.
At a nonselected pole, \eqref{eq:other} gives valuation at least
$\tau-GN+i=32+i>0$ for the beta coefficient.

Every denominator $2h+1$ with $h<Np$ is below $2Np<p^2$.
Nonselected terms in the rational constant therefore have scaled
valuation at least $\tau-GN+i-(i+2)=30>0$. At a selected address
$pa$, the surviving terms in $p^s\sigma_{pa}(s)$ satisfy
$2h+1=p(2v+1)$, so
\[
 h=pv+(p-1)/2,\quad 0\le v<a,\qquad
 p^s\sigma_{pa}(s)\equiv\chi_4(p)\sigma_a(s)\pmod p.
\]
Combining this with $(-1)^{pa}=(-1)^a$ and
\eqref{eq:selected} in \eqref{eq:q} proves \eqref{eq:surviving}.
\end{proof}

\subsection{A finite nonzero seed}
We need only one nonzero reduction of $\widetilde q$. At
$u_a=96-2a$, form the truncated local product
\begin{equation}\label{eq:seed-jet}
 J_a(w)=(u_a+w)\prod_{\substack{v\text{ odd}\\|v|\le239}}
 (u_a-v+w)^3\prod_{b\ne a}(2(b-a)+w)^{-B_b(96)}
                         \pmod{w^{B_a(96)}}.
\end{equation}
Then $\widetilde c_{a,i}=[w^{B_a-i}]J_a(w)$. There are
$W+31=2077$ coefficients. Two exact calculations give
\begin{equation}\label{eq:seed-residues}
 \widetilde q\equiv3738\pmod{10007},\qquad
 \widetilde q\equiv5333\pmod{10009}.
\end{equation}
Both moduli are prime by trial division. Pole differences have
absolute value at most $192$, and harmonic denominators at most
$191$, so these are legitimate reductions of a rational number.
Either residue proves $\widetilde q\ne0$.

One calculation multiplies the truncated products in
\eqref{eq:seed-jet}. The other expands their logarithmic derivatives
and recovers Taylor coefficients recursively. At the central pole,
its factor $w$ is removed before inversion and restored afterwards.
The second method inverts only nonzero numerator differences of
absolute value at most $335$ and Taylor indices below $31$.
Both methods agree on all $2077$ coefficients at both primes.

\subsection{Proof of Theorem~\ref{thm:main}}
Suppose all fifteen beta values are rational, and let $T$ be a
positive integer clearing their denominators. By \eqref{eq:Dn},
$TD_nL_n$ is an integer for every positive multiple $n$ of $96$.
Equation~\eqref{eq:cleared-decay} makes these integers tend to zero.

The fixed rational $\widetilde q$ is nonzero by
\eqref{eq:seed-residues}. For every sufficiently large prime $p$
outside the finite set dividing $T$ or the numerator or denominator
of $\widetilde q$, the beta values are integral at $p$.
Proposition~\ref{prop:surviving} makes their coefficients in
$p^\tau\ell_{Np}$ divisible by $p$, while its constant is a unit.
Thus $\ell_{Np}\ne0$, and \eqref{eq:coordinate-change} gives
$L_{Np}\ne0$. Infinitely many nonzero integers $TD_{Np}L_{Np}$
therefore tend to zero, a contradiction.\qed

\section{Computational certificates and review}\label{sec:computations}
The proof uses finite calculations at three points: the arithmetic
integral, the maximum of the real phase, and the nonzero seed.
Each is performed with exact integer or rational arithmetic. Decimal
values in the text are illustrations of the certified bounds.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Calculation & Size & Certified conclusion \\
\midrule
Arithmetic partition & $38\,371$ intervals & $A_{\rm cert}<41/5$ \\
Critical polynomial & degree $33$ & $\max\Phi<-18.83$ \\
Seed coefficients & $2077$ at each of two primes & $\widetilde q\ne0$ \\
\bottomrule
\end{tabular}
\end{center}

The program \texttt{certify\_fifteen.py} generates the rational event
partition and computes its maxima by sweeping the jumps in $y$.
A separate C++ program, \texttt{verify\_fifteen\_arithmetic.cpp},
recomputes every supplied midpoint maximum by direct floor evaluation
on the cells. Thus the second calculation checks the maxima; completeness
of the event partition follows from the affine-offset argument in
Section~\ref{sec:decay} and its explicit enumeration in the first program.

The polynomial calculation in \texttt{certify\_phase\_polynomial.py}
multiplies the factors in \eqref{eq:critical-polynomial}, checks every
coefficient sign, brackets its positive root, and encloses the logarithms
used in \eqref{eq:phase-certificate}. The arithmetic program also
checks the weaker phase bound $-18.83$ by a separate concavity argument.

For the seed, \texttt{seed\_fifteen.py} uses truncated products over
finite fields. The separate calculation
\texttt{verify\_fifteen\_seed.py} uses the Taylor recurrence described
after \eqref{eq:seed-residues}. It computes all coefficients before
comparing them with the saved product calculation. Both give the
residues in \eqref{eq:seed-residues}. The scripts, certificate data,
and reproduction commands accompany the source in \texttt{checks/}.

The work was prepared with OpenAI Codex using GPT-6-Astra max.
The isolated-pole refinement and the fifteen-value conclusion were
obtained separately in two research sessions using the same public
sources, without access to each other's unpublished work. This paper
combines the subsequent comparison into one proof. The supplied
calculations have been replayed for this manuscript.

An independent mathematical audit of the complete fourteen-page version,
reported on 11 November 2026, found no mathematical error or gap affecting
Theorem~\ref{thm:main}. It checked the general arguments and independently
reproduced the arithmetic integral, the phase bound, and all $2077$ seed
coefficients at both primes. The audit accepts the stated classical inputs,
including Stirling's formula and the prime number theorem; it is not
formal verification. The accompanying audit record identifies the
reviewed version and the verification scope.

\appendix
\section{The remaining clearing exponents}\label{app:small}
The isolated-pole estimate handles the large odd primes. Here we
supply the bounds at $2$ and at odd primes with $p^2\le7n$.
These estimates follow the local-series and Legendre bounds in
\cite[Sections 4.1 and 4.5]{krisman}. Their purpose is to show that
the small odd primes cost only $o(n)$ after factorial normalization,
whereas the prime $2$ contributes the term $15\log2$.

\subsection{Clearing the coefficients}
Put $Z=3\#\Lambda_n=\tfrac{15}{2}n+6$. For odd $p$, define
\[
 \lambda_p=\lfloor\log_p(7n)\rfloor,\qquad
 \nu_p(a)=3\sum_{\ell\in\Lambda_n}v_p(2a+1+2\ell)
                         -\sum_{b\ne a}B_bv_p(b-a).
\]
At $2$, use
\[
 \lambda_2=\lfloor\log_2n\rfloor,\qquad
 \nu_2(a)=1-Z-\sum_{b\ne a}B_bv_2(b-a).
\]
The factor $n-2a+2u$ in the local series \eqref{eq:local-series}
is integral at odd primes, so it can be omitted in a lower bound.
At $2$, its constant and linear terms are divisible by $2$.
Each half-integer numerator constant has valuation $-1$, giving
the term $-Z$ in $\nu_2$.

Every nonzero numerator integer or pole difference has absolute value
below $7n$, and each pole difference has absolute value at most $n$.
The series rule from Lemma~\ref{lem:local}, now with slope
$\lambda_p$, therefore gives
\begin{equation}\label{eq:small-local}
 v_p(a_{i,a})\ge\nu_p(a)-\lambda_p(B_a-i).
\end{equation}
The harmonic sums satisfy
$v_p(\sigma_a(i+2))\ge-(i+2)\lambda_p$ at odd $p$ and are
integral at $2$. Hence the integer exponents
\begin{align}
 e_p&=\max\left(0,\max_{0\le a\le n}(-\nu_p(a)+33\lambda_p)\right)
                &&(p\text{ odd},\ p^2\le7n),                 \label{eq:small-ep}\\
 e_2&=\max\left(0,\max_{0\le a\le n}(-\nu_2(a)+31\lambda_2)\right)
                                                               \label{eq:two-ep}
\end{align}
clear all beta coefficients and the rational constant in
\eqref{eq:forms}. The factors $2^{i+2}(i)_2$ only improve these
valuation bounds.

\subsection{Their cost after factorial normalization}
Legendre's formula gives
\begin{equation}\label{eq:legendre-lower}
 v_p(n!)\ge\frac{n}{p-1}-(\lambda_p+1).
\end{equation}
For each pole block $I_j(n)$, split the differences $b-a$ at zero.
Counting multiples of $p^k$ on the resulting two intervals gives
\[
 \sum_{\substack{b\in I_j(n)\\b\ne a}}v_p(b-a)
 \le\frac{\#I_j(n)}{p-1}+2(\lambda_p+1).
\]
After summing over the $31$ blocks,
\begin{equation}\label{eq:pole-cost}
 \sum_{b\ne a}B_bv_p(b-a)
 \le\frac{\gamma n+31}{p-1}+62(\lambda_p+1).
\end{equation}

For odd $p$, the integers $2a+1+2\ell$ consist of a negative
and a positive progression of odd integers, of lengths
\[
 A_-=(1+r)n-a+1,\qquad A_+=a+rn+1.
\]
The absolute values in either progression are $1,3,\ldots,2A-1$,
with $A=A_-$ or $A=A_+$. Their product is $(2A)!/(2^AA!)$, so
Legendre's formula gives
\[
 v_p\left(\frac{(2A)!}{2^AA!}\right)
       \ge\frac{A}{p-1}-(\lambda_p+1),
\]
since $2A<7n$. The lengths satisfy $A_-+A_+=Z/3$. Each product
occurs with multiplicity three, so the two estimates give
\[
 3\sum_{\ell\in\Lambda_n}v_p(2a+1+2\ell)
       \ge\frac{Z}{p-1}-6(\lambda_p+1).
\]
Combining this with \eqref{eq:pole-cost} yields
\[
 -\nu_p(a)\le\frac{Gn+25}{p-1}+68(\lambda_p+1).
\]
Equations \eqref{eq:small-ep} and \eqref{eq:legendre-lower} now give
\[
 e_p-Gv_p(n!)
 \le\frac{25}{p-1}+(68+33+G)(\lambda_p+1)
 \le128(\lambda_p+1).
\]
The maximum with zero in \eqref{eq:small-ep} causes no problem:
when it is attained at zero, the left side is nonpositive.
There are $O(\sqrt n)$ such primes, and
$(\lambda_p+1)\log p=O(\log n)$, so their total cost is $o(n)$.

At $2$, equation \eqref{eq:pole-cost} with $\lambda_2$ gives
\[
 -\nu_2(a)\le Z-1+\gamma n+31+62(\lambda_2+1)
            =(G+15)n+36+62(\lambda_2+1).
\]
Using $v_2(n!)\ge n-\lambda_2-1$ and \eqref{eq:two-ep}, we obtain
\[
 e_2-Gv_2(n!)\le15n+36+107(\lambda_2+1).
\]
Its contribution to $\log D_n-G\log(n!)$ is therefore at most
$15n\log2+o(n)$, as used in Section~\ref{sec:decay}.

\end{document}